\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{XCharter}
\usepackage[french,english]{babel}
\usepackage{microtype}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{setspace}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{titlesec}
\titlespacing*{\section}{0pt}{2.2ex plus 1ex}{1.2ex}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}
\usepackage{framed}
\setlist{nosep,leftmargin=*}
\newcommand{\q}[1]{«\,#1\,»}

\newcommand{\Zh}{\widehat{\mathbb Z}}
\newcommand{\Fh}{\widehat F_2}
\newcommand{\GT}{\widehat{\mathrm{GT}}}
\newcommand{\SEE}{S\hat{\hat{\mathcal E}}}
\theoremstyle{plain}
\newtheorem{proposition}{Proposition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\title{An exercise of Grothendieck and Lemma~9 of Lochak--Schneps}
\author{Michel Hua\\ \small Independent researcher, Paris\\ \small ORCID 0009-0002-8304-0683}
\date{15 December 2026}

\begin{document}

\maketitle

\begin{abstract}
On page 35 of folder 145 of the Grothendieck fonds of Montpellier, Grothendieck reduces a statement about a profinite extension to this: for $p \in \Zh^*$ and generators $l_\infty, l_1, l_0$ of the profinite fundamental group of $\mathbf P^1 \smallsetminus \{0, 1, \infty\}$ with $l_\infty l_1 l_0 = 1$, the relation (14) $l_\infty^p l_1^p l_0^p = 1$ forces $p = 1$; he leaves it as \q{Exercice\,!}. Lochak and Schneps assert the same fact, without argument, in the proof of Lemma~9 of their 1997 paper in \emph{Inventiones}, in other variables and for another range of exponents. This note writes out the change of variables ($p = -n$, the generators inverted), compares the two ranges, which do not contain each other, and gives the edition's proof by a dihedral quotient, checked in Lean for every odd $p$; the same quotient also settles the even exponents, so that the relation holds exactly for $p \in \{0, 1\}$. The fact may well be folklore, and the note claims no priority. The transcription of the page was checked on the facsimile by the author.
\end{abstract}

\section{The page}

Folder 145 (37 pages) bears the title \q{Printemps 81 (vieille rédaction) : notes manuscrites (s.d.)}. The leaves themselves carry no date; no more precise date is offered here.

Pages 32--37 (his pp.~15--17) study a group $\SEE$ of systems $(p, \sigma, g_0, g_1, g_\infty)$, with $p \in \Zh^*$ a multiplier, $\sigma \in \mathfrak S_3$ a permutation of $\{0, 1, \infty\}$ and $g_i \in \widehat\pi$ \q{rectificateurs}, acting on $\widehat\pi$, the profinite completion of $\pi = \pi_1(\mathbf P^1_{\mathbb C} \smallsetminus \{0,1,\infty\})$, which is free profinite on $l_0, l_1$, with $l_\infty l_1 l_0 = 1$. On page~34 he notes that the systems with $g_0 = g_1 = g_\infty = 1$ form a subgroup; on page~35 he characterises it by a relation (13) between $p$ and $\sigma$, settles the discrete case $p = \pm 1$, and states the exercise \cite{batch2} (abbreviations expanded, the parenthesis he writes under the line put back in place, the edition's words in brackets):
\begin{framed}\itshape
[Ce sous-groupe], qui peut se décrire comme l'ensemble des $(p, \sigma)$ ($p \in \Zh^{*}$, $\sigma \in \mathfrak{S}_3$) tels que l'on ait
\[
(13)\qquad l_{\sigma(0)}^{\,p}\, l_{\sigma(1)}^{\,p}\, l_{\sigma(\infty)}^{\,p} = 1 ,
\]
\upshape[\ldots]\itshape

Sans doute il est vrai que le même résultat est valable dans $\SEE$, i.e.\ que la relation (13) implique forcément $p \in \{\pm 1\}$. Il (quitte à corriger par un $\tilde\sigma_i$, ou $\sigma \in \Gamma_P$) revient au même de dire que la relation
\[
(14)\qquad l_\infty^{\,p}\, l_1^{\,p}\, l_0^{\,p} = 1
\]
(pour un $p \in \Zh^{*}$ fixé) implique $p = 1$.

Exercice\,!
\end{framed}
\noindent Here $\Gamma_P$ is the set of pairs $(\sigma, p)$ with $p = \pm 1$ that satisfy (13), the discrete case settled just before, and the $\tilde\sigma_i$ are the elements of page~34 that change $p$ into $-p$ (his relation (12)).

He writes \q{même} as an abbreviation, an m with a circumflex, both in \q{le même résultat} and in \q{revient au même}. The word ending the line is \q{Il}, the parenthesis is written under the line, and nothing stands between them and \q{revient}. The page therefore states that the conjecture is \emph{equivalent}, after a correction by a $\tilde\sigma_i$, to the implication (14)~$\Rightarrow p = 1$. The page was transcribed by a model and checked against the facsimile by the author.

The reduction is right. Relation (13) is the case $g_i = 1$ of the defining relation of $\SEE$; the right order is $l_{\sigma(\infty)}^p l_{\sigma(1)}^p l_{\sigma(0)}^p = 1$, since the page's order, $l_{\sigma(0)}^p l_{\sigma(1)}^p l_{\sigma(\infty)}^p = 1$, is false for $\sigma = 1$, $p = 1$ ($l_0 l_1 l_\infty = [l_0, l_1] \ne 1$). For $\sigma$ even, $(\sigma(\infty), \sigma(1), \sigma(0))$ is a cyclic rotation of $(\infty, 1, 0)$, and (13) is a conjugate of (14). For $\sigma$ odd it is a cyclic rotation of $(0, 1, \infty)$, and (13) is conjugate to $l_0^p l_1^p l_\infty^p = 1$, the inverse of (14) for $-p$. So (13) for $(p, \sigma)$ is (14) for $\operatorname{sg}(\sigma)\,p$, and \q{(13) implies $p = \operatorname{sg}\sigma$} is \q{(14) implies $p = 1$}. This is what the correction by $\tilde\sigma_i$ does: by (12) of page~34 it changes $p$ into $-p$.

\section{The statement in Lochak and Schneps}

Lochak and Schneps \cite{ls97} work in the free profinite group $\Fh$ on $x, y$ and put $z = (xy)^{-1}$, so that $xyz = 1$. The group $\GT$ is the set of invertible pairs $(\lambda, f) \in \Zh^* \times \Fh'$ satisfying three relations; with $f = 1$, the first and third are empty, and the second, written $f(z,x)\,z^m f(y,z)\,y^m f(x,y)\,x^m = 1$ with $m = \frac12(\lambda - 1)$ \cite[p.~572]{ls97}, becomes
\[
z^m\, y^m\, x^m = 1 .
\]
Their Lemma~9 \cite[p.~583]{ls97}: if $(\lambda, f) \in \GT$, the $\mu$ with $(\mu, f) \in \GT$ are exactly $\pm\lambda$. It was proved just before its statement (by a Campbell--Hausdorff computation, prime by prime, modulo the second derived subgroup); they add \q{another simple argument for the first part}: the composite $F_\lambda^{-1} F_\mu$ corresponds to the pair $(\lambda^{-1}\mu, 1)$;
\begin{framed}\small
Set $n = (\lambda^{-1}\mu - 1)/2$; if this pair is in $\GT$ it must satisfy relation (II), i.e.\ $x^n z^n y^n = 1$. But this is possible if and only if $n = 0$ or $-1$.
\end{framed}
No argument is given for the last sentence. Their $x^n z^n y^n = x^n (z^n y^n x^n) x^{-n}$ is a conjugate of the relation above. Schneps's survey cites the lemma for relation (II) alone: \q{it is not difficult to show that if $f \in \Fh'$ satisfies relation (II) for some $\lambda$, then it satisfies relation (II) also for $-\lambda$ but not for any other value (cf.\ [LS2], Lemma~9)} \cite[\S1.3, p.~188]{schnepssurvey}. For $f = 1$, $\lambda = 1$, this is again the statement that $z^n y^n x^n = 1$ only for $n \in \{0, -1\}$.

Here $\lambda^{-1}\mu$ is a unit, so the exponents concerned are the $n \in \Zh$ with $2n + 1 \in \Zh^*$. (Units of $\Zh$ are odd, so $n$ exists, and it is unique.)

\section{The change of variables, and the two ranges}

Put
\[
l_\infty = z^{-1}, \qquad l_1 = y^{-1}, \qquad l_0 = x^{-1}, \qquad p = -n .
\]
Then $l_0, l_1$ generate $\Fh$ freely, $l_\infty l_1 l_0 = z^{-1} y^{-1} x^{-1} = (xyz)^{-1} = 1$, and
\[
l_\infty^{\,p}\, l_1^{\,p}\, l_0^{\,p} = z^{n}\, y^{n}\, x^{n} .
\]
So the relation of Lochak and Schneps for $n$ is (14) for $p = -n$, and their conclusion $n \in \{0, -1\}$ is $p \in \{0, 1\}$. Some inversion is needed: (14) takes the powers in the order of the product $l_\infty l_1 l_0 = 1$, while their relation takes them in the order $z, y, x$, the reverse of $xyz = 1$. The condition $2n + 1 \in \Zh^*$ becomes $1 - 2p \in \Zh^*$, that is, $2p \not\equiv 1 \pmod \ell$ for every odd prime $\ell$. The two statements therefore match up to this change of variables, and differ in their range:

\begin{itemize}
\item the page: $p \in \Zh^*$, conclusion $p = 1$;
\item Lochak--Schneps: $p \in \Zh$ with $1 - 2p \in \Zh^*$, conclusion $p \in \{0, 1\}$;
\item the Lean card of the edition: every odd $p \in \Zh$ (that is, $p \equiv 1 \bmod 2$), conclusion $p = 1$.
\end{itemize}
The page's range lies inside the Lean card's. Neither contains the range of Lochak and Schneps, nor does theirs contain either:
\begin{itemize}
\item $p = -1$ is a unit, hence odd, and $1 - 2p = 3$ is not a unit. The page and the Lean card exclude it; the assertion of Lochak and Schneps does not cover it ($n = 1$).
\item Let $e \in \Zh = \prod_\ell \mathbb Z_\ell$ have component $0$ at $\ell = 2$ and $1$ at every odd $\ell$. It is even and not a unit, and $1 - 2e$, with components $1$ and $-1$, is a unit. Lochak and Schneps exclude it ($n = -e$); the page and the Lean card say nothing about it. (So does $p = 0$, trivially.)
\end{itemize}
On the rational integers their hypothesis holds only for $2n + 1 = \pm 1$, that is $n \in \{0, -1\}$, where the relation is trivially true: their assertion has content only for exponents outside $\mathbb Z$. The page's and the Lean card's statements already have content at $p = -1, 3, 5, \dots$

\section{The proof}

\begin{proposition}\label{prop}
Let $\Fh$ be free profinite on $l_0, l_1$ and $l_\infty = (l_1 l_0)^{-1}$, so that $l_\infty l_1 l_0 = 1$. Let $p \in \Zh$.
\begin{enumerate}[label=(\alph*)]
\item If $p$ is odd, then $l_\infty^p l_1^p l_0^p = 1$ if and only if $p = 1$.
\item If $p$ is even, then $l_\infty^p l_1^p l_0^p = 1$ if and only if $p = 0$.
\end{enumerate}
Hence $l_\infty^p l_1^p l_0^p = 1$ if and only if $p \in \{0, 1\}$. In particular \textup{(14)} forces $p = 1$ for $p \in \Zh^*$, and, with $xyz = 1$, $z^n y^n x^n = 1$ \textup{(}or $x^n z^n y^n = 1$\textup{)} holds if and only if $n \in \{0, -1\}$, for every $n \in \Zh$.
\end{proposition}

\noindent\emph{Whose is what.} The statement for $p \in \Zh^*$ and the reduction to it are the page's; the page gives no proof. The assertion for $n$ with $2n + 1 \in \Zh^*$ is Lochak and Schneps's, without proof. Part~(a), with its proof, is the edition's (checked in the Lean file \cite{leanfile}). Part~(b) is added in this note, by the same quotient, and is checked in Lean with the conclusion $p \in \{0, 1\}$ \cite{leanfile}; the last two sentences, which rest on the change of variables of \S3, are not in Lean.

\begin{proof}
Every $p \in \Zh$ is odd or even, since $\Zh / 2\Zh = \mathbb Z/2$, and $p = 0$, $p = 1$ satisfy the relation. For an element $g$ of a finite group $G$, $g^p$ means $g^{\bar p}$ with $\bar p$ the residue of $p$ modulo $|G|$.

Let $N \ge 1$ and let $D_N$ be the dihedral group of order $2N$, with two reflections $s, t$ whose product $r = ts$ is a rotation of order $N$. Since $\Fh$ is free profinite on $l_0, l_1$, there is a continuous homomorphism $\Fh \to D_N$ with $l_0 \mapsto s$, $l_1 \mapsto t$; it sends $l_\infty$ to $r^{-1}$. The residue of $p$ modulo $2N$ has the parity of $p$.

(a) If $p$ is odd, $s^p = s$ and $t^p = t$, so $l_\infty^p l_1^p l_0^p \mapsto r^{-p}\, t s = r^{1 - p}$. If the relation holds, $p \equiv 1 \pmod N$ for every $N$, so $p = 1$, as $\Zh = \varprojlim \mathbb Z/N$.

(b) If $p$ is even, $s^p = t^p = 1$, so $l_\infty^p l_1^p l_0^p \mapsto r^{-p}$. If the relation holds, $p \equiv 0 \pmod N$ for every $N$, so $p = 0$.

The rest follows by the reduction of \S1 and the change of variables of \S3.
\end{proof}

\begin{remark}
For $p = e$ (\S3), the relation holds in every finite nilpotent quotient of $\Fh$: such a quotient is the product of its Sylow subgroups, $e$ acts as $0$ on the $2$-part and as $1$ on the odd part, and both $l_\infty^0 l_1^0 l_0^0$ and $l_\infty l_1 l_0$ are $1$. It fails in $D_3 = \mathfrak S_3$, where $e$ acts as $4$ and the image is $r^{-4} = r^{-1}$. So no argument through nilpotent quotients alone (pro-$\ell$ completions, or the computation prime by prime that precedes Lemma~9, which gives $(\lambda^{-1}\mu)_\ell = \pm 1$ for each $\ell$ separately) can prove the assertion of Lochak and Schneps: one needs a quotient whose order has two prime factors, as $\mathfrak S_3$ does.
\end{remark}

\noindent\emph{What the Lean file checks.} The file \cite{leanfile} works without a free profinite group, which Mathlib lacks. A profinite integer is a compatible family $p = (p_n)$, $p_n \in \mathbb Z/n$ for $n \ne 0$ (\texttt{Compatible}); $x^p$ in a finite group $G$ is $x$ to the residue $p_{|G|}$ (\texttt{hatPow}); and (14) is read in every finite quotient (\texttt{Rel14}): for every finite group $G$ and $x, y, z \in G$ with $zyx = 1$, $z^p y^p x^p = 1$, with $x, y, z$ standing for $l_0, l_1, l_\infty$. It proves \texttt{dihedral\_witness} (in \texttt{DihedralGroup N}, for odd $m$, $x = \mathrm{sr}\,1$, $y = \mathrm{sr}\,0$, $z = (yx)^{-1}$: $z^m y^m x^m = 1 \iff m \equiv 1 \bmod N$), \texttt{rel14\_iff} (if $p_2 = 1$, then \texttt{Rel14} $p$ holds iff $p_n = 1$ for all $n \ne 0$), \texttt{rel14\_unit\_iff} (the page's form, every $p_n$ a unit) and \texttt{rel14\_zero} ($p = 0$ satisfies \texttt{Rel14}). For part~(b) it proves \texttt{dihedral\_witness\_even} (for even $m$, $z^m y^m x^m = 1 \iff m \equiv 0 \bmod N$), \texttt{rel14\_iff\_of\_even} (if $p_2 = 0$, then \texttt{Rel14} $p$ holds iff $p_n = 0$ for all $n \ne 0$) and \texttt{rel14\_iff\_zero\_or\_one} (\texttt{Rel14} $p$ holds iff $p = 0$ or $p = 1$); the repository's continuous integration builds it. Outside the file are the passage from $\Fh$ to its finite quotients (standard), the change of variables of \S3, and the page's consequence for the systems of $\SEE$ with trivial rectifiers.

\section{What this note claims}

It claims no novelty and no priority; the fact is elementary and may be folklore. Grothendieck left it as an exercise in a folder titled \q{Printemps 81}; Lochak and Schneps asserted it without argument in 1997, and Schneps's survey of the same year calls it \q{not difficult}; the edition supplies a short proof, checked in Lean for odd $p$, and this note adds the even case, also checked in Lean. The discrete case is Drinfeld's \cite[\S4, Proposition~4.1]{drinfeld90}. We found no proof of the profinite statement in \cite{drinfeld90,ls94,ls97,hs00,nakamura94,furusho10,enriquez}: the arguments there are discrete, abelian, pro-$\ell$ or prounipotent, and none uses a finite quotient that is not nilpotent, as the proof of \S4 must (remark of \S4). We have not read Ihara's paper \cite{ihara94} or the book of Ribes and Zalesskii \cite{rz}.

\subsection*{Use of language models}
The transcription of page~35, the literature search, the dihedral proof, its Lean formalisation and a first draft of this text were made with a language model, Claude Opus~5.5 (Anthropic), under the author's direction. A second model, Kimi (Moonshot AI), checked the change of variables of \S3 and the remark of \S4, and repeated the search for a published proof. The author checked the reading of page~35 on the facsimile and is responsible for the text; the proofs of \S4 are checked by Lean.

\begingroup\raggedright

\endgroup

\end{document}